\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One prime denominator on a quartic surface},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries One prime denominator on a quartic surface}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 25 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We construct a recursive localisation of the integers on
which a family of smooth rational quartic surfaces has
computably enumerable complete solubility.
Two coordinates of a witness can be positive integers
and the third the reciprocal of a single prime.
We select prime values of a binary cubic form in a
congruence class, bound competing directions by a unit
equation and exclude unwanted parameters by an upper sieve.
A fourth witness permits polynomial input coding and exact
counts of representatives, even when all witnesses range
over the localisation and one counts modulo units.
For polynomial values on ordinary integers in the chosen
prime set, Iwaniec's theorem gives a decision algorithm in
degree two after we refine the selection, whereas membership
for binary cubic values is undecidable.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}
The theorem of Davis, Putnam, Robinson and
Matiyasevich~\cite{DPR,Mat} represents computably
enumerable sets by integer equations. In their preprint,
Sun and Xie~\cite{SX} use four nonnegative or five
unrestricted integer witnesses. Poonen~\cite{Poonen03}
constructs localisations of the integers with undecidable
Diophantine problem. Here we ask how few primes are needed
in one witness over a suitably chosen recursive localisation.
The set of primes is part of the construction. In particular
our result leaves the three- and four-variable problems over
the ordinary integers open.

Consider the surface \(V(A^3+2B^3)=1\).
The point \((A,B,V)=(1,1,1/3)\) shows how one prime can
suffice for a point. The problem is to choose infinitely
many primes so that the directions of \emph{all} points
satisfying a parameter-dependent congruence are known.
Theorem~\ref{th:prime91} gives an exact description of
these directions. Corollary~\ref{cor:large91} gives
undecidability on a recursive set of integer parameters
of density arbitrarily close to one.

Heath-Brown and Moroz~\cite{HBM91} supply the prime values
in progressions. Figure~\ref{fig:prime91} shows where we use
the freedom to choose among them. The estimates for unit
equations and the decision argument for quadratics are
included from~\cite{Full56} so that both the sparsity
condition and the underlying algorithms are explicit.

\begin{figure}[ht]
\centering
\begin{tikzcd}
  \text{prime values in a box}\arrow[r]&
  \text{one direction per prime}\arrow[d]\\
  \text{one output per representative}&
  \text{isolated integer parameters}\arrow[l]
\end{tikzcd}
\caption{The unit bound controls other directions. A
congruence sieve and a fourth variable prevent one direction
from certifying an unintended input.}
\label{fig:prime91}
\end{figure}

Theorem~\ref{th:four91} uses a fourth variable to give
a polynomial transformation of inputs. We keep potential
rational parameters on the finite lists even before their
denominators are inverted. This ensures that adding a prime
cannot activate a previously overlooked point.

We also ask if a polynomial on ordinary integer tuples
takes any value in the chosen prime set. Iwaniec~\cite{Iwa91}
provides enough prime values of binary quadratics to meet
additional requirements in the selection.
Theorem~\ref{th:targetprime91} gives the simultaneous
thresholds of two variables and degree three for this
question. The test for membership in the selected set
is part of the question.

\section[Height at bounded prime support]{A height bound with a bounded number of prime divisors}
\label{sec:smallrad36}

We need a uniform estimate while the primes in a unit equation
vary. The number of primes can be held fixed during each search.
R.~Zhang~\cite{ZRad36} gives a stronger result without this
restriction. H.~Pasten~\cite[Theorem 1.1]{Pasten36} gives a
quantitative improvement. We include a proof of just the special
case needed here. It uses Zhang's interpolation by finite
differences and Pasten's weighted evaluation set, determinant
and congruence corrections~\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
We keep the interpolation dimension fixed, so a fixed number
of boxes suffices for all the rounding errors. This avoids any
estimate for a product of valuations. A finite trigonometric
polynomial will suffice to choose the interpolation prime.

\begin{lemma}\label{lem:rad36}
Fix \(s\ge1\) and \(\varepsilon>0\). For coprime positive
integers \(a,b\) put \(c=a+b\), \(R=\operatorname{rad}(abc)\)
and \(H=\log c\). If \(\omega(abc)\le s\), then
\[
                         H<R^\varepsilon
\]
for all sufficiently large \(R\), uniformly in the primes.
Consequently \(H\le X^{o(1)}\) uniformly when
\(\omega(abc)\le s\) and all primes of \(abc\) are at most \(X\).
In particular the absolute values of the prime exponents in
rational solutions of \(u+v=1\) supported on any such set of
at most \(s\) primes are bounded by \(X^{o(1)}\).
\end{lemma}

\begin{proof}
Take \(0<\varepsilon\le1\) and fix an integer
\(m>3000/\varepsilon\). We first establish the interpolation
estimate with this fixed \(m\). Multi-indices are nonnegative,
\(|y|=\sum_i y_i\), and \(w^y=\prod_i w_i^{y_i}\), with
\(0\le i<m\).

\paragraph{An evaluation set.}
For a prime \(q\) and integers \(v_i\equiv i\bmod m\),
\(|v_i|\le mq/2\), set
\[
 D=(m+1)q,\qquad K=(m+2)q,\qquad
 V=\{(x,y)\in\Z\times\mathbb N^m:
          |y|\le K,\ 0\le mqx+v\cdot y<K\}.
\]
Write \(\mathcal V\) for \(V\) together with its translate
by one in the \(x\)-direction. Give \(x\) weight \(q\) and
each \(y_i\) weight one. Evaluation on \(V\) is injective on
rational polynomials of weight less than \(D\).

Indeed, suppose such a nonzero polynomial \(P\) vanishes on \(V\).
On the larger set given by \(y\ge0,\ mqx+v\cdot y\ge0\),
its values have bounded denominators and some value is nonzero,
by first varying \(x\) and then the \(y_i\).
Scale \(P\) so these values are integral and at least one
is prime to \(q\). On \(\F_q[u,T_0,\ldots,T_{m-1}]\) define
a linear functional by sending \(u^jT^y\) to zero unless
\(j\equiv v\cdot y\bmod mq\), in which case use
\[
                 P((j-v\cdot y)/(mq),y)\bmod q .
\]
This functional is nonzero. For nonnegative \(a_i\equiv v_i\bmod mq\)
consider the ideal
\[
 I=(u^m-1,\ u^{a_i}T_i-1\ (0\le i<m)).
\]
Multiplication of a monomial by \(u^{mq}-1\) gives a
first difference in \(x\) under the functional. Each factor
\(u^{a_i}T_i-1\) gives a difference shifting \(y_i\) by one
and \(x\) by \((a_i-v_i)/(mq)\). These operations preserve
the support congruence and lower polynomial weight by at
least \(q\) and one, respectively, before reduction.
Since \((u^m-1)^q=u^{mq}-1\), any product of \(K\)
generators has enough such differences to annihilate \(P\),
even after leaving at most \(q-1\) factors of \(u^m-1\)
unpaired with a full block. Thus the functional kills \(I^K\).

With subscripts read cyclically, the same ideal is generated by
\(T_0-1\) and the \(uT_i-T_{i-1}\). Both presentations
impose \(u^m=1\) and \(T_i=u^{m-i}\) and follow from them.
The \(T_i\) therefore span the quotient by \(I\).
Reducing coefficients successively modulo \(I\) shows that
modulo \(I^K\) it suffices to take one \(T_i\) times fewer than
\(K\) of the latter generators. Every monomial so obtained
has \(j<K\) and \(|y|\le K\). Whenever the support congruence
holds it evaluates at a point of \(V\). This would make
the functional zero, proving injectivity.

\paragraph{The determinant estimate.}
Call a rational number a \(Q\)-unit if its numerator and
denominator are prime to the integer \(Q\ge2\). Suppose
\(z,w_i\) are \(Q\)-units with \(z\ne1\) and
\[
 z\equiv1\bmod Q^q,\qquad
 \rho_i w_i\equiv\rho_*\bmod Q ,
\]
where the \(\rho_i,\rho_*\) are positive integer \(Q\)-units
at most \(\exp(t)\), with \(0\le t\le\log Q\).
Let \(h\) be the logarithm of the largest absolute entry
of the primitive integral vector proportional to
\((z^x w^y)_{(x,y)\in\mathcal V}\). We claim that
\begin{equation}\label{eq:radheight36}
              \frac{\log Q-t}{2}
                \le \frac hD+\frac{t}{m+1}+O_m(1).
\end{equation}
Write \(n=x+\lceil K/2\rceil\), so \(0\le n=O(D)\)
on \(\mathcal V\). The primitive entries are
\(b_{x,y}=\gamma z^n w^y\) for a single \(Q\)-unit
\(\gamma\), by primitivity. With columns indexed by \(\mathcal V\) and
multi-index binomials denoting products, take integral rows
\[
 \begin{aligned}
 A_{r,\nu}&=\binom nr\binom y\nu
                 &&(qr+|\nu|<D),\\
 B_\beta&=b_{x,y}\binom y\beta
                 \rho_*^{K-|y|}\rho^{y-\beta}
                 &&(|\beta|<D/2).
 \end{aligned}
\]
In the second row set an entry to zero unless \(y\ge\beta\).
Put \(f_i=\rho_iw_i/\rho_*\). A rational relation would give
\(P(x,y)+z^n f^y G(y)=0\), with \(P\) of weight less than
\(D\) and \(G\) of degree less than \(D/2\). Subtracting
\(z\) times this equation from its translate in \(x\) shows
that \(P(x+1,y)-zP(x,y)\) vanishes on \(V\). It is identically
zero, so comparison of top weights gives \(P=0\), and then
\(G=0\) by injectivity. The binomial bases in the two rows
imply independence.

Take a nonzero square minor using all rows. By the binomial
theorem each \(B_\beta\) is a sum of rows
\[
  \gamma\rho_*^{K-|\beta|}w^\beta
  \binom{\nu}{\beta}(z-1)^r(f-1)^{\nu-\beta} A_{r,\nu}
                 \qquad(r\ge0,\ \nu\ge\beta)
\]
where we extend the formula for \(A_{r,\nu}\) to all weights.
The sum truncates on the finite column set. Subtract the terms
of weight less than \(D\), using coefficients with denominators
prime to \(Q\). The remaining row is divisible by \(Q^{D-|\beta|}\)
in this localisation. Thus the original integral determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).

There are \(\asymp_m D^m\) rows of the second kind and
\(O_m(D^m)\) of the first, since \(r\le m\) there.
The entries of the first kind are at most \(\exp(O(D))\),
and those of the second at most
\(2^K\exp(h+(K-|\beta|)t)\) in absolute value.
The determinant expansion, with \(N_1\) the number of second
rows, gives
\[
 \sum_\beta (D-|\beta|)(\log Q-t)
       \le N_1(h+qt)+O_m(DN_1).
\]
Here the logarithm of the factorial of the matrix size is
\(O_m(N_1\log D)\). This proves~\eqref{eq:radheight36}.

\paragraph{Congruences from a large triple.}
We allow any upper bound \(W\ge\log R\) to handle small
radicals at the same time. Suppose that along a sequence
with \(W\to\infty\) we have \(H\ge\exp(\varepsilon W)\).
Arrange \(a\le b\), let \(\alpha_k\) run through the at most
\(s\) primes of \(ab\), and write
\[
 z=-a/b=-\alpha^{e},\qquad A=\max_k|e_k|,\qquad
 (H-\log2)/W\le A\le H/\log2 .
\]
The lower bound follows from \(b\ge c/2\).
Set
\[
 d=\lfloor H/(2W)\rfloor,\quad
 Q_0=\prod_{p\mid c}p^{\lfloor v_p(c)/d\rfloor},\quad
 G=\min\{(\log A)/4,(\log Q_0)/2\}.
\]
Then \(Q_0^d\mid c\), and
\(H-dW\le d\log Q_0\le H\), hence \(W\le\log Q_0\le3W\)
for large \(W\). In particular \(G\ge\varepsilon W/8\).

For \(1\le j<\sqrt A\) round the components of \(je/A\)
to form an integral vector \(b(j)\). Partition the error
vectors \(b(j)-je/A\) into \(O_{m,s}(1)\) boxes of side
at most \(1/m\). Group the pairs
\[
                (j,\rho),\qquad 1\le\rho\le Q_0\exp(-G),
\]
by box and by the residue of \(\rho\alpha^{b(j)}\) modulo
\(Q_0\). One group has
\(N\gg_{m,s}\sqrt A\exp(-G)\ge c_{m,s}A^{1/4}\) members
for some \(c_{m,s}>0\). Its \(j\)'s are distinct, since for
fixed \(j\) the allowed \(\rho\)'s are distinct modulo \(Q_0\).
Their gcd with \(Q_0\) is the same for all \(\rho\), as
\(\alpha^{b(j)}\) is a unit there. Divide all corrections
\(\rho\) and \(Q_0\) by this common gcd, calling the new modulus
\(Q\) and keeping \(\rho\) for the new corrections. We now have
\[
 Q^d\mid c,\qquad 1\le\rho\le Q\exp(-G)=\exp(t),\qquad
 \rho\alpha^{b(j)}\ \text{constant and invertible modulo }Q .
\]

\paragraph{Choosing \(q\).}
Let \(J\) denote the selected set of \(j\)'s. We need a prime
\(d/4<q\le d\) for which the classes \(qj/A\) meet every open
arc of radius \(\xi=1/(4m)\) in \(\mathbb R/\Z\).
Here is a direct second moment argument. For fixed \(h\ge1\) put
\(S_h(r)=\sum_{j\in J}\exp(2\pi\mathrm i hrj/A)\).
Orthogonality over a period and periodicity give
\[
        \sum_{1\le r\le d}|S_h(r)|^2\le (A+d)hN ,
\]
since each \(j\) has at most \(h\) matches modulo \(A\)
after multiplication by \(h\).
Fix an integer \(L>1/\xi^2\). Except for
\(O_m((A+d)/N)\) integers \(r\le d\), all
\(|S_h(r)|<N/(4L)\) for \(1\le h<L\). For these good \(r\)
and every real \(\theta\), expansion of the square gives
\[
 \frac1N\sum_{j\in J}
 \frac1L\left|\sum_{h=0}^{L-1}
       \exp(2\pi\mathrm i h(rj/A-\theta))\right|^2
                    >\frac12 .
\]
Outside the indicated arc about \(\theta\), the individual
normalised squares are at most \(1/(4L\xi^2)\), by the
geometric sum formula. Thus no such arc is empty.

There are \(\gg d/\log d\) primes in \((d/4,d]\).
For completeness, writing \(\vartheta(n)=\sum_{p\le n}\log p\),
the primes between \(\lceil n/2\rceil\) and \(n\), excluding the
lower endpoint, divide \(\binom n{\lfloor n/2\rfloor}\).
Iteration gives \(\vartheta(n)\le2n\log2+O(\log n)\).
The same binomial is at least \(2^n/(n+1)\), and its valuation
at \(p\) is at most \(\lfloor\log n/\log p\rfloor\) by the
factorial formula. Hence
\(\vartheta(n)\ge n\log2-O(\sqrt n\log n)\) upon removing
higher prime powers. The asserted count follows by subtraction.
The exceptional integers are \(o(d/\log d)\), since
\(A/d=O(W)\), \(\log d=O(\log A)\) and
\(W=O_\varepsilon(\log A)\). The required prime therefore exists.

\paragraph{Final height comparison.}
Fix one selected pair \((j_*,\rho_*)\). For \(0\le i<m\)
choose a selected pair \((j_i,\rho_i)\) with
\(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Set \(\lambda_i=(j_i-j_*)/A\) and
\(w_i=\alpha^{b(j_i)-b(j_*)}\).
We can choose \(v_i\equiv i\bmod m\) with
\[
           |\lambda_i-v_i/(mq)|\le1/(4mq).
\]
Since \(|\lambda_i|\le A^{-1/2}\), we have \(|v_i|\le mq/2\)
eventually. The selected congruences give
\(\rho_iw_i\equiv\rho_*\bmod Q\), and \(z-1=-c/b\)
is divisible by \(Q^q\) since \(q\le d\).

On \(\mathcal V\) the range of \(x+\lambda\cdot y\)
has length at most \(1+K/(mq)+K/(2mq)\le4\).
The exponent of \(\alpha_k\) in \(|z^xw^y|\) equals
\[
       e_k(x+\lambda\cdot y)+
           \sum_i y_i\big(b_k(j_i)-b_k(j_*)-\lambda_i e_k\big).
\]
The summands in parentheses are bounded in modulus by \(1/m\)
by the common box. Thus the range of this exponent has
length at most \(4|e_k|+2K/m\).
Subtracting each minimum exponent gives primitive integral
coordinates up to signs. Consequently
\[
               h\le4\log(ab)+2KW/m\le8H+2KW/m .
\]
Since \(H/q\le12W\) eventually, \(K/D\le2\) and
\(t\le3W\), inequality~\eqref{eq:radheight36} now yields
\[
 \varepsilon W/16\le G/2
      \le 103W/m+O_m(1).
\]
This contradicts the choice of \(m\).

Taking \(W=\log R\) gives the first assertion. Taking
\(W=s\log X\ge\log R\) and allowing arbitrarily small
\(\varepsilon>0\) gives the second, even for bounded \(R\).
Clearing denominators in \(u+v=1\),
removing the common factor and rearranging signs gives such
a coprime triple. Every prime exponent of \(u,v\) is bounded
in absolute value by \((\log c)/\log2\).
\end{proof}

For an actual computation on a given finite support one may
instead use the explicit bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36}.
This separates the finite test from the asymptotic estimate.

\subsection{A height estimate for finitely many translates}

We use the interpolation method of Zhang and
Pasten~\cite{ZRad36,Pasten36} in the form proved in
Section~\ref{sec:smallrad36}. For a more general number field
claim see also T.~Tanaka's preprint
\href{https://hexagonmath.org/pdf/2612.02221v1}{\emph{An
Unconditional Sub-Exponential \(abc\) Inequality over Arbitrary
Algebraic Number Fields}}. The argument here needs neither
that claim nor a linear \(abc\) inequality.

\begin{lemma}\label{lem:heights88}
Fix \(K\) of degree \(d\), a finite set of at least \(d+1\)
distinct elements \(a\) of \(K\), and \(s\). Suppose all \(x-a\)
are nonzero and their finite divisors together are supported
above at most \(s\) rational primes at most \(X\). Then
the absolute logarithmic height of \(x\in K\) is at most
\(X^{o(1)}\), uniformly in these primes.
\end{lemma}

\begin{proof}
Use the usual absolute values on \(K\),
normalised for the product formula. For a nonzero integral
ideal \(\mathfrak a\) write
\(L(\mathfrak a)=d^{-1}\log N\mathfrak a\).
Suppose along a sequence with \(W=\log X\to\infty\) that
\(H=h(x)\ge\exp(\epsilon W)\) for some \(\epsilon>0\).

At each archimedean embedding at most one of the shifts
can satisfy
\(
 |\sigma(x-a)|<c\max(1,|\sigma x|)
\)
for a sufficiently small fixed \(c>0\).
Indeed outside a fixed disc all the distances are large,
and inside it use the minimum spacing. Choose \(a\) avoiding
every such exception and choose a second shift \(a'\ne a\).
Put \(z_0=(x-a')/(a-a')\). Thus \(h(z_0)=H+O(1)\), and
\(1-z_0\) has finite positive valuation mass
\[
 \sum_{\mathfrak p}
       \max(0,\operatorname{ord}_{\mathfrak p}(1-z_0))
                          L(\mathfrak p)=H+O(1).
\]
This follows by computing the height of \(1/(1-z_0)\),
whose archimedean contribution is bounded. Allow also the
fixed primes in the shift differences.

Let \(h_K\) be the class number and \(\mu\) the number of
roots of unity in \(K\). Put \(z=z_0^{h_K\mu}\).
For each prime ideal in the divisor of \(z_0\) choose a
generator of \(\mathfrak p^{h_K}\) whose archimedean log
coordinates are \(O_K(1+L(\mathfrak p))\). This follows
by subtracting the weighted mean and reducing modulo the lattice
of ordinary units in the product formula hyperplane.
Together with fundamental units these give a list \(\alpha\)
of bounded length such that
\[
 z=\alpha^e,\qquad
 \sum_i h(\alpha_i)\ll W,\qquad
 \sum_i |e_i|h(\alpha_i)\ll H,\qquad
 H/W\ll A:=\max_i|e_i|\ll H .
\]
Indeed the contribution from the finite places satisfies
\[
 \sum |\operatorname{ord}_{\mathfrak p}(z_0)|L(\mathfrak p)
 \le 2h(z_0).
\] The remaining unit in the expression for
\(z_0^{h_K}\) has height \(O(H)\), so its coordinates in
the fixed unit lattice are \(O(H)\).
Raising to \(\mu\) removes the torsion. The lower bound
for \(A\) follows from \(h(z)=h_K\mu h(z_0)\).

Let \(C\ge1\) be fixed so large that the sum of
\(L(\mathfrak p)\) over the positive divisor of \(1-z_0\)
is at most \(CW\). Write
\[
 D_0=\lfloor H/(3CW)\rfloor,\qquad
 \mathfrak q_0=
   \prod_{\operatorname{ord}_{\mathfrak p}(1-z_0)>0}
   \mathfrak p^{\lfloor\operatorname{ord}_{\mathfrak p}(1-z_0)/D_0\rfloor}.
\]
Then \(L(\mathfrak q_0)\asymp W\) by the mass estimate
and rounding. All the \(\alpha_i\) are units at
\(\mathfrak q_0\) and \(z\equiv1\bmod\mathfrak q_0^{D_0}\).
The constants in these comparisons are independent of the
interpolation dimension \(m\) below.

Fix \(m\ge3\). For integers \(1\le j<\sqrt A\) round
\(je/A\) to an integral vector \(b(j)\). Group the errors
by boxes of side \(1/m\). Put
\[
 G=\min\{(\log A)/(4d),L(\mathfrak q_0)/2\}\gg_\epsilon W .
\]
For every \(j\) use all nonzero algebraic integers \(\rho\)
with every archimedean modulus at most
\(\exp(L(\mathfrak q_0)-G)\). By lattice counting there are
\(\gg_K N\mathfrak q_0\exp(-dG)\) choices. For fixed \(j\)
their products \(\rho\alpha^{b(j)}\) are distinct modulo
\(\mathfrak q_0\), by the norm bound on a difference.
Grouping also by this residue gives one box and residue
with a set \(J\) of \(\gg_m A^{1/4}\) distinct indices.

All the corrections in this group have the same ideal
\(\mathfrak g=(\rho,\mathfrak q_0)\).
Set \(\mathfrak q=\mathfrak q_0/\mathfrak g\).
Choose an integral ideal \(\mathfrak b\) of bounded norm
in the class of \(\mathfrak g\), coprime to \(\mathfrak q_0\).
Indeed one may fix in each class more pairwise coprime
representatives than the bounded number of primes in
\(\mathfrak q_0\), by ideal approximation.
Choose \(\gamma\) with \((\gamma)\mathfrak g=\mathfrak b\)
and every archimedean modulus
\(\ll_K\exp(-L(\mathfrak g))\), again by balancing with units.
After multiplying each correction by \(\gamma\), they are
integral, units at \(\mathfrak q\), and their products
with \(\alpha^{b(j)}\) agree modulo \(\mathfrak q\).
Their archimedean moduli are bounded by \(\exp(t)\) with
\[
             0\le t\le L(\mathfrak q)-G+O(1).
\]
In particular \(L(\mathfrak q)\gg_\epsilon W\).

Use the prime selection argument in the proof of
Lemma~\ref{lem:rad36} with \(D_0\) in place of its upper
endpoint \(d\). Indeed \(A/D_0=O(W)\),
\(\log D_0=O(\log A)\) and \(W=O_\epsilon(\log A)\), so
the same second moment excludes \(o(D_0/\log D_0)\) integers.
There is a prime \(D_0/4<q\le D_0\) such that the classes
\(qj/A\), \(j\in J\), meet every open arc of radius \(1/(4m)\).
Fix \(j_*\in J\). As there, choose \(j_i\in J\), \(0\le i<m\),
and put
\[
  \lambda_i=(j_i-j_*)/A,\qquad
  w_i=\alpha^{b(j_i)-b(j_*)},\qquad
  |\lambda_i-v_i/(mq)|\le1/(4mq),\qquad v_i\equiv i\bmod m.
\]
Here \(|v_i|\le mq/2\) for large \(X\).
Writing \(\rho_i,\rho_*\) for the corrected integers gives
\(\rho_i w_i\equiv\rho_*\bmod\mathfrak q\).

For clarity, the determinant estimate \eqref{eq:radheight36}
over \(K\) in this notation reads
\[
       \frac{L(\mathfrak q)-t}{2}
            \le \frac{h_*}{D}+\frac{t}{m+1}+O_m(1).
\]
Here \(D=(m+1)q,\ B=(m+2)q\), and \(h_*\) is the logarithmic
projective height of
\((z^u w^y)_{(u,y)\in\mathcal V}\) for the same evaluation
set with bound \(B\). To see this, use the rows of that proof
with \(b_{u,y}=z^{u+\lceil B/2\rceil}w^y\), without making
the vector primitive. The injectivity of rational evaluation
persists over \(K\) by rank, and row independence uses only
\(z\ne1\). At the primes of \(\mathfrak q\) the binomial row
subtraction gives divisibility by
\(\mathfrak q^{\sum_\beta(D-|\beta|)}\) with local unit
denominators. There the local maximum of the \(b_{u,y}\)
is one. At every other finite place the determinant is bounded
by this local maximum raised to the number of second rows.
At infinity use the same row estimates with the local
maximum, the bound \(\exp(t)\) on each correction, and
the normalised archimedean weights. The product formula for
the nonzero minor now gives precisely the displayed estimate.

On \(\mathcal V\) the range of \(u+\lambda\cdot y\) has
length at most four. Hence the exponent of each \(\alpha_i\)
has range of length at most \(4|e_i|+2B/m\) by the common
error box. Translating each exponent interval to start at
zero only rescales the projective vector. Therefore
\[
       h_*\le\sum_i(4|e_i|+2B/m)h(\alpha_i)
             \ll H+BW/m .
\]
Since \(H/q\ll W\), the determinant estimate gives
\(G/2\le C'W/m+O_m(1)\) with \(C'\) independent of \(m\).
Choosing \(m\) sufficiently large and then letting \(X\)
grow gives the required contradiction.
\end{proof}

\begin{lemma}\label{lem:twounits88}
Fix \(K\), \(0\ne\Delta\in\Z\) and \(s\). If \(u,u+\Delta\)
are nonzero and their finite divisors are supported above at
most \(s\) rational primes at most \(X\), then
\(h(u)\le X^{o(1)}\) uniformly, for the absolute logarithmic
height.
\end{lemma}
\begin{proof}
Suppose \(H=h(u)\ge X^\epsilon\) along a sequence, and
put \(W=\log X,\ z_0=-u/\Delta\). As in the generator
construction of Lemma~\ref{lem:heights88},
\(z_0^{h_K\mu}\) is a product of a bounded number of
algebraic numbers of heights \(O(W)\) with integer
exponents \(O(H)\). Here \(h_K\) is the class number
and \(\mu\) is the number of roots of unity in \(K\).
The fixed prime divisors of \(\Delta\) are harmless.
At any embedding \(\sigma\), if \(|1-\sigma z_0|<1/2\),
apply Matveev's complex logarithm bound
\cite[Corollary 2.3]{Matveev88} to the logarithm of the
product. Use principal logarithms of the factors and add
an integer multiple of \(\log(-1)=\mathrm i\pi\) to take
the principal argument, with coefficient \(O(H)\).
The form is nonzero since \(h(z_0)=H+O(1)\).
The bound gives
\[
     \log^+ |1-\sigma z_0|^{-1}
                 \ll W^{O(1)}\log(2H)=o(H).
\]
Indeed sufficiently close to one the resulting logarithm
has modulus \(O_K(|1-\sigma z_0|)\), and outside that
neighbourhood the assertion is immediate.
Computing the height of \(1/(1-z_0)\) therefore gives
\[
 \sum_{\mathfrak p}\max(0,\operatorname{ord}_{\mathfrak p}
                (1-z_0))L(\mathfrak p)=H+o(H),
 \qquad L(\mathfrak p)=[K:\Q]^{-1}\log N\mathfrak p .
\]
The support of \(1-z_0\) also has bounded size.
From the choice of \(D_0=\lfloor H/(3CW)\rfloor\)
onwards the proof of Lemma~\ref{lem:heights88} now applies
verbatim. The rounded ideal still has logarithmic norm
between constant multiples of \(W\), since the change
in the mass divided by \(D_0\) is \(o(W)\). This gives the
same contradiction.
\end{proof}

\section{Quadratic equations over the selected rings}
We record the uniform reduction from the accompanying
manuscript~\cite{Full56}. It explains why the insertion
of auxiliary primes is needed.
\begin{definition}\label{def:rank89}
Fix \(K\) and an infinite recursive set \(S\) of its prime
ideals. Write \(Q_r(B_S)\) for solubility of one polynomial
over \(\mathcal O_K\) of degree at most two in any finite
number of unknowns in \(B_S\), with quadratic part of
rank \(r\) over \(K\). Denote their union by \(Q(B_S)\).
The coefficients may equivalently lie in \(K\), by clearing
denominators. For \(a\in K^\times\) let
\[
 \mathcal N_S(a)\quad\Longleftrightarrow\quad
       a\notin K_v^{\times 2}\text{ for some }v\in S .
\]
For a finite Galois extension \(E/K\) and a conjugacy class
\(C\), let \(\Phi_S(E,C)\) ask whether some \(v\in S\)
unramified in \(E\) has arithmetic Frobenius in \(C\).
A positive truth table is a computable finite expression in
the answers to queries, using only conjunction, disjunction
and the two truth constants.
\end{definition}

\subsection{Quadratic equations by rank}

We give details of the reduction because the primes inverted
here need not include all the places above a rational prime.
We use the local and global representation theorems of
Colliot-Th\'el\`ene and Xu~\cite{CTX}, the quaternion norm
and approximation theorems in~\cite{Voight}, and ray class
reciprocity~\cite{MilneCFT}. All fields are given by exact
arithmetic in finite bases. The finite computations below
can use ordinary algorithms for ideals, units and class groups.
For clarity, a ray group can be computed from a class group,
unit residues and signs. A required ray field can also be
found by enumeration. Enumerate abelian extensions of the
computed ray group order and test that their conductors
divide the modulus by the local ramification groups and the
real places. The existence and uniqueness theorems of class
field theory identify the result. To compute an Artin map,
factor coprime ideal representatives and compute Frobenius.

\begin{proposition}\label{prop:quad89}
Uniformly for \(S\) as above, the ranks other than two and
three are jointly decidable. Rank three reduces to at most
one positive query to \(\mathcal N_S\). Rank two reduces by
a positive truth table to \(\Phi_S\), with the tests for
primes in a specified finite set made directly using \(S\).
\end{proposition}

\begin{proof}
Complete squares and clear denominators to obtain affine
coordinates \(y=Dx+t\) with \(D,t\) integral over
\(\mathcal O_K\), \(\det D\ne0\), and equation
\[
         q(y_1,\ldots,y_r)+\sum_{j>r}\lambda_j y_j=c,
           \qquad q=\sum_{i=1}^r a_i y_i^2
\]
with integral coefficients and \(a_i\ne0\). 
Describe the image of \(B_S^n\) inside \(B_S^n\) by
enumerating its residues modulo \(m B_S\), where \(mD^{-1}\)
is integral. This is exact because adding \(m B_S^n\)
preserves the image. The quotient is the product of the
finite local quotients at \(v\mid m,\ v\notin S\).
Work with one resulting coset at a time. If a radical
variable has a nonzero linear coefficient \(\lambda\),
test the equation modulo \(m\lambda B_S\). Correct the
error by changing that variable by a multiple of \(m\).
Otherwise discard the free coordinates. Constants and
one-variable equations are decidable directly. We are left with
\begin{equation}\label{eq:ball89}
  q(y)=c,\qquad y\in a+m B_S^r,\qquad
  q(y)=\sum_{i=1}^r A_i y_i^2,\qquad A_i\ne0 ,
\end{equation}
where \(a\) is integral and all coefficients are integral.

For \(c=0\) test the origin. A split binary cone gives two
lines, handled by linear algebra over \(K\) and congruences
in fractional ideals. In detail, on a line \(y=t u\) the
allowed \(t\)'s are intersections of translates of fractional
ideals at the noninverted places. Only finitely many places
differ from the integral condition, and the Chinese remainder
theorem in a fractional ideal suffices. For \(r\ge3\) test
isotropy by Hasse--Minkowski. In the isotropic case weak
approximation on the nonzero cone follows from the dense
chart \(uv=q'(w)\), \(u\ne0\), obtained by splitting a
hyperbolic plane. This chart is dense at smooth local points
by local parameters. At a place admitting zero in the coset
one may scale down a nonzero isotropic vector. Approximate
at the finitely many noninverted places dividing \(m\),
then multiply by an algebraic integer congruent to one
there to the required precision and clearing the remaining
denominators elsewhere. The ideals involved are coprime.

For \(c\ne0,\ r\ge3\) test existence over \(K\) by applying
Hasse--Minkowski to \(q\perp\langle-c\rangle\), using a
hyperbolic chart to avoid a zero last coordinate. Find a
point \(e\) by enumeration. At noninverted finite places
require the local integral coset in \eqref{eq:ball89}.
Only primes of \(m\) or poles of \(e\) can cause a failure.
A failed local test is detected at finite precision by
compactness. At any smooth solution one partial derivative
has finite valuation \(t_0\), so an approximate zero to
valuation greater than \(2t_0+h\) certifies a lift retaining
precision \(h\). This also handles the preceding cone test
on a coset excluding zero.

In rank at least four take a good odd \(v_0\in S\), where
\(q\) is isotropic by reduction and lifting. Multiply \(e\)
by \(\delta\in\mathcal O_K\) supported on \(S\) to clear
its poles there, taking generators of principal powers of
the finitely many necessary prime ideals. For the target
\(\delta^2 c\) use \(\delta e\) at inverted places and
multiply the given local points by \(\delta\) elsewhere.
Theorem 6.1 of~\cite{CTX}, for representation of the unary
form with that coefficient, gives a point integral away
from \(v_0\), approximating the specified points at all
noninverted divisors of \(m\). Divide by \(\delta\).

\subsubsection*{The one sign in rank three}
Write \(q=\langle A,B,C\rangle\) and \(a_*=-ABCc\).
In the quaternion algebra \(\mathcal D=(-BC,-AC)_K\)
send \(y\) to \(w=Ay_1 i+By_2 j+y_3ij\). Then
\(\operatorname{nrd}(w)=ABCq(y)\) and \(w^2=a_*\).
Use \(e\) also for the reference quaternion. An invertible
conjugator taking \(e\) to \(w\) is \(e+w\) when its norm
is nonzero. Otherwise take \((e-w)u\) for an invertible
pure quaternion \(u\) perpendicular to \(e\).
Indeed \(ue=-eu\) and the two norms of \(e\pm w\) sum to
\(4\operatorname{nrd}(e)\). The centraliser is the quadratic
\'etale algebra generated by \(e\). Consequently
\[
         \epsilon_v(w)=(\operatorname{nrd}(\alpha),a_*)_v,
               \qquad w=\alpha e\alpha^{-1},
\]
is independent of the conjugator and classifies the orbits
of \(\operatorname{SL}_1(\mathcal D)(K_v)\). Equality of
signs says precisely that a centraliser norm corrects the
quotient of the two conjugator norms.

Take a finite set \(W\) containing the dyadic places, poles
of \(e\) and divisors of \(ABCcm\). Outside \(W\) each
integral point has sign \(+1\). One of \(e\pm w\) has unit
norm and the perpendicular lattice to \(e\) is unimodular,
so \(u\) may have unit norm in the sense of valuation zero.
Two units have trivial Hilbert symbol at an odd place.
On the admitted local points at \(v\in W\setminus S\)
compute the possible signs by subdividing residue balls.
The conjugator formulas with nonzero norm give open sets
of constant sign after sufficiently fine subdivision, since
units congruent to one to precision \(>2v(2)\) are squares.
Use a Hensel certificate within such a ball or discard
nonsolutions by congruences. Compactness gives termination,
as every solution has a neighbourhood with a certified
sign and every nonsolution has a discarded neighbourhood.

If these local sets are nonempty, a global point exists
exactly when at least one of the following holds.
\begin{enumerate}
\item The finite sets allow a product of signs equal to \(+1\).
\item \(\mathcal N_S(a_*)\) holds.
\item Some real place splits \(\mathcal D\) and has \(a_*<0\).
\end{enumerate}
Necessity follows by reciprocity applied to a global
conjugator. For sufficiency, correct a negative product
at a single place in the second or third case. The reduced
norm is onto at finite places and split real places. Use
positive reduced norms at real division places. Prescribe
all remaining signs as positive.

Here are details ensuring that no class group condition is
lost. Enlarge \(W\) by the correcting finite place if needed.
Choose \(b\in K^\times\) by weak approximation with local
square classes producing these signs on \(W\) and the chosen
signs of the norms at the real places. Let \(I\) be the
part of \((b)\) away from \(W\). Take a prime outside \(W\)
in the class of \(I\) for the narrow ray modulus supported
at \(W\) with exponents \(>2v(2)\). Such primes exist by
Chebotarev. Its quotient by \(I\) is generated by a totally
positive element locally congruent to one at this precision.
Multiply \(b\) by that generator. All unchecked symbols
are now positive except possibly at the new prime, where
reciprocity forces the same sign. The global quaternion
norm theorem~\cite[Chapter 14]{Voight} supplies a conjugator
of this norm. Its image \(e'\) of \(e\) lies in the desired
orbit at each noninverted finite place. Take a finite place in \(S\)
where \(\mathcal D\) splits and use strong approximation for the norm-one
group away from it and infinity~\cite[Chapter 28]{Voight}.
At finitely many places approximate local conjugators of
\(e'\) into the desired cosets, including all exceptional
places and poles of \(e'\) outside \(S\). Elsewhere the
integral norm-one groups preserve integrality at good places.
This is an open condition in the restricted product and gives
the required global point. All cosets for the original equation
use the same \(a_*\), so only one query is needed.

\subsubsection*{Transferring the denominators in rank two}
Let \(q=Ay_1^2+By_2^2\) and \(c\ne0\).
In the quadratic \'etale algebra \(L=K[\theta]\),
\(\theta^2=-AB\), write
\[
       z=Ay_1+\theta y_2,\qquad z\bar z=Ac .
\]
Use the maximal order of \(L\), the product order in the
split case. The image of the integral lattice is a full
sublattice. Choose a nonzero integer \(M\) so that
\(M\mathcal O_L\) lies in the image of \(m\mathcal O_K^2\).
At noninverted places the permissible \(z\)'s are integral
and form a finite list of residues modulo \(M\) there.
Include in \(W\) the divisors of \(MAc\), the ramified
places of \(L/K\), and the places ramified in the normal
closure over \(K\) of the ray field of \(L\) modulo \(M\).
In the split case use the ray field of \(K\).
Outside \(W\) there is no residue condition.

At \(v\notin W\) an inert place forces zero valuation on
\(z\). At a split place the two valuations are \(k,-k\).
They can be nonzero only at inverted places. Classify a
choice of first prime \(\mathfrak P\) above a split \(v\)
by its ray class modulo \(M\) in \(L\). For \(L=K\times K\)
use the first component and the ray class of \(v\) in \(K\).
Each class occurs at split places outside \(W\) by
Chebotarev. Indeed a ray automorphism extends to the normal
closure fixing \(L\), and a place with the resulting
Frobenius has a choice of prime giving that automorphism.
The condition on the base place is a finite union of
conjugacy classes. Thus asking whether the class occurs
over \(S\setminus W\) uses only positive Frobenius queries
with a finite exclusion. In this proposition for general
\(S\), interpret a query with finite exclusions by adjoining
a quadratic extension ramified at every excluded place.
Choose a nonsquare of odd valuation at the excluded places
by approximation, compute all additional ramified places
and check those directly for membership and the original
Frobenius condition. For the rest take the inverse image
of the desired classes in the compositum.

If \(\mathfrak P'\) has the same class as \(\mathfrak P\),
write \(\mathfrak P'/\mathfrak P=(\eta)\) with
\(\eta\equiv1\bmod M\). Multiplication by
\((\eta/\bar\eta)^k\) moves the pair \(k,-k\) to the new
place without changing the norm or any required residue.
In the split case use \((\eta^k,\eta^{-k})\).
One representative place per available class suffices.
These representatives need not themselves belong to \(S\).
Choose them effectively, distinct outside \(W\), by
enumeration, before knowing any query answers. Given any
selected subset of classes, test solubility with the finite
support consisting of their representatives and \(S\cap W\).
A solution over \(B_S\) transfers to this test for the set
of available classes. Conversely, when all selected classes
are available, transfer each pair back to a place of \(S\).
The transfers add divisors, so coincident target places
cause no difficulty.

For completeness, on a finite support \(T\) first list
the possible ideals of \(z\) off \(T\). The nonnegative
orders over each noninverted place have their residue-degree
weighted sum prescribed by \(Ac\), giving a finite list.
Test principality modulo the classes above \(T\), obtaining
a generator \(z_0\) in the localisation when possible.
All candidates are \(z_0\) times a unit of this localisation.
Unit generators follow from ordinary units and a basis
of the lattice of relations among the inverted prime
classes. The equation that the unit norm equal
\(Ac/(z_0\bar z_0)\) is a linear system in the finitely
generated \(T\)-unit group of \(K\). Coordinates in known
generators may also be found by exhaustive search after
checking membership by valuations. Simultaneously impose
the permitted residues by enumerating exponents modulo
the exponent of the finite residue unit group away from
\(T\). Solve by integer linear algebra, including torsion.
This retains the exact norm, even when \(z_0\) is a
nonunit modulo \(M\). Take the disjunction over the
successful subsets of the conjunctions asserting availability
of their members. This proves the positive reduction.
\end{proof}

\begin{theorem}\label{th:uniform89}
Suppose \(S\) is a recursive infinite set of primes
congruent to \(47\bmod60\). Suppose it meets every
compatible Frobenius class in every finite Galois
extension of \(\Q\) infinitely often. Then single
equations of degree at most two are decidable uniformly
over all \(\mathcal A[S^{-1}]\), where \(\mathcal A\)
is an order in a number field.
\end{theorem}
\begin{proof}
For a finite Galois extension \(M/\Q\), compatibility
is tested by listing elements of the Galois group of
the compositum with \(\Q(\zeta_{60})\) whose image on
that cyclotomic field is the automorphism of exponent 47.
Every class obtained by restriction to \(M\) is met
infinitely often by hypothesis, and the other unramified
classes do not occur.
Now let \(F\) be arbitrary. Put \(T_F=\{v:v\mid p,\ p\in S\}\).
We can decide \(\Phi_{T_F}(D,C)\) for every finite Galois
extension \(D/F\). Take its normal closure \(M/\Q\).
Above rational primes ramified in \(M\), check the finitely
many places directly. For the other primes enumerate
\(g\in\operatorname{Gal}(M/\Q)\). Let \(j\) be the least
positive exponent with \(g^j\) fixing \(F\) pointwise.
Keep \(g\) if \(g^j|_D\in C\). Indeed for a place of \(M\)
with rational Frobenius \(g\), its residue degree over
\(\Q\) is the order of \(g\), and the decomposition group
over \(F\) is the intersection of \(\langle g\rangle\)
with \(\operatorname{Gal}(M/F)\). The place below in
\(F\) has residue degree \(j\) and its Frobenius on
\(D\) is \(g^j|_D\). All choices of a place above the
rational prime are accounted for by using every conjugate
of \(g\). Test the retained classes for compatibility as
above. In particular quadratic nonsplitting is decidable
by also checking ramified places. Proposition~\ref{prop:quad89}
applies to \(T_F\).

Finally take a positive integer \(m\) with
\(m\mathcal O_F\subseteq\mathcal A\).
The image of \(\mathcal A[S^{-1}]\) modulo
\(m\mathcal O_F[S^{-1}]\) is computable by taking
the image of the order in the finite quotient and
discarding the components over inverted primes.
The whole ring is the preimage of this finite list.
Substitute each residue tuple plus \(m\) times unrestricted
variables in \(\mathcal O_F[S^{-1}]\), preserving degree.
This proves the uniform decision assertion.

\end{proof}

\section[One prime denominator on a quartic]{A quartic surface with a single prime in the denominator}
\label{sec:prime91}

We change the two linear factors of the reciprocal equation
to an irreducible binary cubic form. This makes it possible
to use just one prime. Multiplication by units now gives
other solutions on the same line. We count the directions
and identify one point on each of them without ambiguity.

For an infinite set \(S\) of primes put
\(R=\Z[S^{-1}]\), \(\mathcal P_S=\{1/p:p\in S\}\). Set
\begin{equation}\label{eq:surface91}
\begin{aligned}
 f(t)&=3+27t+81t^2,& A&=3X-1,\\
 B&=-f(t)A+f(t)^8(1+3Y),&
 F(A,B)&=A^3+2B^3,\\
 P(t,X,Y,V)&=V F(A,B)-1 .
\end{aligned}
\end{equation}
A direction is the projective point \([A:B]\).
For fixed rational \(t\) the change from \(X,Y\) to
\(A,B\) is an invertible affine change over \(\Q\).

For \(v,t\in\mathbb N=\{0,1,\ldots\}\) put
\begin{equation}\label{eq:order91}
         v\preceq t\quad\Longleftrightarrow\quad
                3 f(v)^8\mid f(t)-f(v).
\end{equation}
This is a partial order. In particular \(f(v)\mid f(t)\)
and \(v\le t\) if \(v\preceq t\). Transitivity follows by
adding the two differences.

\begin{theorem}\label{th:prime91}
Let \(W\subseteq\mathbb N^2\) be computably enumerable,
and let \(b_0\) be a computable nondecreasing unbounded
function on the natural numbers. There exists an infinite
recursive set \(S\) of primes congruent to \(47\) modulo
\(60\), with
\[
 \#(S\cap[1,z])\le b_0(\lfloor z\rfloor),\qquad
 \sum_{p\in S}p^{-\epsilon}<\infty\quad(\epsilon>0),
\]
having the following properties.
\begin{enumerate}
\item There is a distinct direction \([a:b]\) for each
\((t,j)\in W\), with \(a,b\) positive coprime integers and
\(p=F(a,b)\in S\). Different pairs use different primes.
At any \(v\in\mathbb N\) the directions of solutions of
\(P(v,X,Y,V)=0\) over \(R\) are precisely the directions
attached to \((t,j)\in W\) with \(v\preceq t\).
\item In each such direction the full solution set in
the transformed coordinates at \(v\) is
\begin{equation}\label{eq:orbit91}
       (u a,u b,1/(p u^3)),\qquad
       u\in R^\times,\quad u\equiv1\bmod 3R .
\end{equation}
It contains exactly one point with \(V\in\mathcal P_S\),
and that point has \(X,Y\in\Z_{>0}\).
\item Over the same support, single equations of degree
at most two in any number of variables are decidable
uniformly over \(\mathcal O[S^{-1}]\) for every order
\(\mathcal O\) in every number field.
\end{enumerate}
Each fibre at a rational parameter is a smooth geometrically
integral rational surface of degree four.
\end{theorem}

In particular, all computably enumerable downward closed
sets for \eqref{eq:order91} arise as solubility sets on
nonnegative inputs. We will show that the order admits
recursive antichains of natural density arbitrarily close
to one. On such a domain we obtain arbitrary counts with
a single prime denominator. The equation does not have
an integer point at these inputs, since \(u a,u b\)
integral would force \(u\) integral.
\subsection{Directions over a finite support}

Let \(T\) be a finite set of primes \(47\bmod60\) and
put \(R_T=\Z[T^{-1}]\). Only nonnegative integer parameters are used.
Write \(m=f(t)\). Then \(v_3(m)=1\), and every prime
divisor of \(m\) other than three is one modulo three,
since \(f(t)=\Phi_3(1+9t)\). Thus \(m\) is prime to
every permitted support.
Call \((t,[a:b])\) admissible over \(T\) if the direction
occurs at \(t\) over \(R_T\). Take a primitive integral
representative with \(a\equiv-1\bmod3\) when possible.
The conditions are exactly
\begin{equation}\label{eq:dir91}
 \begin{gathered}
     a\equiv-1\bmod3,\qquad F(a,b)\in R_T^\times,\\
     \frac{b+f(t)a}{f(t)^8}\ \in\ 1+3R_T .
 \end{gathered}
\end{equation}
In fact \(A,B\) at a solution are a unit times a primitive
integer pair since \(F(A,B)\) is a unit. Reduction at
three fixes the sign of the primitive pair, and the
multiplier must be one modulo three. The last condition
is unchanged by such scaling. Conversely \eqref{eq:dir91}
gives \(X,Y,V\) over \(R_T\) by direct division.
For a fixed pair and parameter the last test is exactly
\[
                b+ma\equiv m^8\pmod{3m^8}
\]
over the ordinary integers, independently of \(T\).
In particular \(b+ma\) is a nonzero multiple of \(m^8\),
which gives
\begin{equation}\label{eq:pmass91}
                 m^7\le (7/3)\max(|a|,|b|).
\end{equation}

\begin{lemma}\label{lem:finite91}
The admissible list over \(T\) is finite and computable.
It is empty for \(T=\varnothing\). When \(\#T\) is
bounded and its primes are at most \(Z\), every
primitive pair with \(F(a,b)\in R_T^\times\) has
\(\log\max(|a|,|b|)\le Z^{o(1)}\).
\end{lemma}
\begin{proof}
Write \(\theta=\sqrt[3]{2}\), let \(\zeta\) be a primitive
cube root of unity and put \(\beta_j=a+b\zeta^j\theta\).
These are units outside \(T\) in \(\Q(\theta,\zeta)\).
Since
\(\beta_0+\zeta\beta_1+\zeta^2\beta_2=0\),
the ratio \(-\zeta\beta_1/\beta_0\) and its complement
are both units there. This ratio is an invertible
fractional linear function of \([a:b]\). Use the
effective two-term unit equation~\cite{GY36} for the
finite enumeration, and Lemma~\ref{lem:twounits88}
for the uniform bound. The height of a primitive pair
differs from that of the ratio by \(O(1)\) on the
logarithmic scale. Now apply \eqref{eq:pmass91}.

For the empty list first consider a unit of
\(\Z[\theta]\). Up to sign and multiplication by a power
of \(\theta-1\) its real value lies in
\([1,1+\theta+\theta^2)\), since
\((\theta-1)(1+\theta+\theta^2)=1\).
Its complex values have modulus at most one.
Inverting the three embeddings, the coefficient of
\(\theta^j\) is strictly between \(-1\) and \(2\)
for \(j=0,1,2\), since \(1+\theta+\theta^2<4\).
Thus each is zero or one. The elements \(1,\theta,\theta^2\)
have norms \(1,2,4\), the pairwise sums have norms
\(3,5,6\), and the sum of all three is the excluded
endpoint. Hence the reduced unit is one.

If \(F(a,b)=\pm1\), the element \(a+b\theta\) is such
a unit. In \eqref{eq:dir91} we have \(3\mid b\).
As \((\theta-1)^3=1+3\theta-3\theta^2\), reduction
modulo three in this order shows that the exponent
is \(3k\). For \(k\ne0\) the coefficient of \(\theta^2\)
in \((1+3\theta-3\theta^2)^k\) has valuation \(1+v_3(k)\).
The linear term gives \(-3k\), while every higher term
has valuation at least \(v_3(k)+j-v_3(j)>1+v_3(k)\)
for \(j\ge2\), also in the convergent expansion for
negative \(k\). Thus \(k=0\), contrary to \eqref{eq:pmass91}.
\end{proof}

\subsection{Controlling all directions at a new prime}

\begin{lemma}\label{lem:plane91}
Fix the old support \(T\).
\begin{enumerate}
\item Among permitted primes \(p\in[Z,2Z]\), at most
\(Z^{2/3+o(1)}\) admit any primitive integer pair
\((a',b')\) with \(p\mid F(a',b')\) and
\(F(a',b')\in R_{T\cup\{p\}}^\times\).
\item Among pairs \(1\le a,b\le C Z\), for fixed \(C\),
giving a permitted prime \(p=F(a,b)\notin T\), at most
\(Z^{1+o(1)}\) admit a primitive pair satisfying the same divisibility
and unit conditions as in (i), with
\([a':b']\ne[a:b]\).
\end{enumerate}
\end{lemma}

\begin{proof}
In \(K=\Q(\theta)\), the order \(\Z[\theta]\) has
discriminant \(-108\). For \(p\equiv47\bmod60\), cubing
is bijective modulo \(p\), so the factorisation type
of \(p\) in \(K\) is \((1,2)\). Only the prime
\(\mathfrak p\) of degree one can divide
\(\beta=a'+b'\theta\). Indeed reduction at the other
prime would force \(p\mid a',b'\). The field has class
number one. Its Minkowski bound is at most
\((4/\pi)(6/27)\sqrt{108}<3\), and any ideal of norm
two is the unique prime \((\theta)\) above two, by
\(\theta^3=2\) and \(N\theta=2\).

Take \(\pi_0\) generating \(\mathfrak p\), balanced by a
unit so all its archimedean moduli are \(O(p^{1/3})\).
For (ii) take instead \(\pi_0=a+b\theta\).
In that case \(p\le 3C^3 Z^3\), so the uniform height
bound with this larger cutoff is still \(Z^{o(1)}\).
Only part (i) restricts \(p\) to the dyadic interval.
In either case
\[
            \beta=\epsilon\pi_0^j,\qquad
            1\le j\le Z^{o(1)},\qquad
            h(\epsilon)\le Z^{o(1)}.
\]
Here \(h\) is absolute logarithmic height and \(\epsilon\)
is a unit outside the fixed support over \(T\).
Indeed Lemma~\ref{lem:finite91} bounds the logarithm
of the absolute norm of \(\beta\), hence \(j\), and
\(h(\pi_0)=O(\log Z)\). There are \(Z^{o(1)}\) possibilities
for \((j,\epsilon)\) by the fixed unit lattice.

For each such choice require the coefficient of \(\theta^2\)
in \(\epsilon\pi_0^j\) to vanish. In (i) this is a
nonzero polynomial of degree \(j\) in the three
integral basis coordinates of \(\pi_0\). Its differential
at one is the coefficient functional applied to
multiplication by \(j\epsilon\), which is nonzero.
The coordinates are \(O(Z^{1/3})\). A nonzero polynomial
of degree \(j\) on a three-dimensional grid of side \(L\)
has at most \(jL^2\) zeros by induction and the univariate
root bound. This proves (i).

In (ii) the same polynomial restricted to \(a+b\theta\)
can vanish identically only if \(j=1\) and
\(\epsilon\in\Q^\times\). Indeed the constant and linear
terms in \(b\) force \(\epsilon\) and \(\epsilon\theta\)
into the span of \(1,\theta\), hence \(\epsilon\) is
rational. The quadratic term then forces \(j<2\).
The identity gives the same direction. In all other
cases the two-dimensional grid bound is \(O(j Z)\).
This gives (ii).
\end{proof}

If the primitive pair uses only \(T\), the earlier
congruence test is unchanged. Thus part (i) allows
auxiliary primes to be added in any fixed compatible
Frobenius class.
\subsection{A prime value avoiding the other parameters}

\begin{lemma}\label{lem:oneprime91}
For any \(t\in\mathbb N\) there are arbitrarily large
permitted primes \(p\) whose addition gives just one
new direction in the admissible list. This direction
occurs precisely at \(v\preceq t\). It has
a primitive representative \(a,b>0\) with \(F(a,b)=p\).
The resulting \(X,Y\) at this representative are positive.
Such a prime can be found by a terminating search.
\end{lemma}

\begin{proof}
Put \(m=f(t)\). Fix an integer
\(L>\max(5,m,\max(T\cup\{1\}))\), to be increased
depending on this parameter. Take
\[
       M=3m^8\cdot4\cdot5
         \prod_{\substack{5<\ell\le L,\ \ell\nmid m\\\ell\ {\rm prime}}}
           \ell .
\]
Choose a fixed residue pair \((a_0,b_0)\bmod M\) as follows.
Modulo \(3m^8\) take
\[
        a_0=-1,\qquad b_0=-f(t)a_0+f(t)^8.
\]
The norm is a unit there. Modulo four take \((1,1)\).
At five and the remaining primes of \(M\) take \((0,1)\).
Thus \(F(a_0,b_0)\) is prime to \(M\) and is \(47\bmod60\).
Moreover at primes \(\ell\le L\) outside \(m\), the
second coordinate is a unit.

Consider the pairs
\[
 a=a_0+M u,\qquad b=b_0+M v,\qquad
             Z<u,v\le Z+H,\quad H=Z(\log Z)^{-c}.
\]
By Heath-Brown and Moroz~\cite[Theorem~2]{HBM91}
there are \(\gg H^2/\log Z\) distinct prime values of
\(F(a,b)\), for a suitable positive \(c\). Here their
module is spanned by \(1,\theta\), their step is
\(M\) and their translating element is \(a_0+b_0\theta\).
The ideal by which they divide has norm one.
There is no fixed prime divisor, by the specified residues
and the pair \((1,0)\) modulo any prime outside \(M\).
The leading norm at \((1,1)\) is positive.

The lower bound constant can be taken independent of \(L\),
although the threshold in \(Z\) may depend on \(L\).
Indeed in (2.32)--(2.36) and (3.1) of~\cite{HBM91}
the local \(\Gamma(\ell)\) is unchanged away from the
step, by invertible translation and scaling. At a prime
of the step it is zero by the unit condition. The factor
\(1-\Gamma(\ell)\) thus increases or stays the same,
and the additional factors \((1-\ell^{-2})^{-1}\)
are at least one. Compare with the same form at step one.

Each prime value yields a primitive pair satisfying
\eqref{eq:dir91} at \(t\), with \(X,Y>0\) for large \(Z\).
The occurrence of any other new direction costs
\(O_{M}(Z^{1+o(1)})\) pairs by Lemma~\ref{lem:plane91}.
We must still exclude unintended parameters for the same
direction. This is needed even for counting just one output.

\paragraph{The additional congruence.}
Suppose the pair passes at \(v'\) and write \(m'=f(v')\).
Primitivity and \(m'^8\mid b+m'a\) imply that at each
\(\ell\mid m'\) the first coordinate is a unit and
\(v_\ell(b)=v_\ell(m')\). The same holds for \(m\).
Thus every prime common to the two numerators has the same
order in both. If \(m'\mid m\), then
\(m^8\equiv m'^8\bmod 3m'^8\) since \(3\nmid m/m'\).
Subtracting the two congruences shows that the second
test holds precisely for \(v'\preceq t\). All such
predecessors are therefore necessary.

Otherwise put \(r=m'/\gcd(m',m)>1\).
Every prime of \(r\) exceeds \(L\), by our choice of
residues. In particular \(r\) is prime to \(M\).
By \eqref{eq:pmass91} we have
\[
    L<m'\ll_M Z^{1/7},\qquad r\ge m'/m,\qquad
                      b+m'a\equiv0\bmod r^8 .
\]
For each \(m'\) the last condition selects one residue
of the box variable \(v\) for each \(u\).
For \(m'>(\log Z)^2\) the sum of the resulting counts is
\[
 \ll \sum_{m'>(\log Z)^2}\frac{m^8 H^2}{m'^8}
                  +O_M(H Z^{1/7})=o_M(H^2/\log Z).
\]
We give the upper sieve for the remaining moduli to
keep the factor \(1/\log Z\) also at fixed \(m'\).

\paragraph{A uniform upper bound.}
Put \(J=r^8\le(\log Z)^{16}\). Let \(g(\ell)\) be the
fraction of pairs modulo \(\ell\) on which \(F\) vanishes.
We have \(g(\ell)\le 4/\ell\) and
\[
           \prod_{\ell\le y}(1-g(\ell))\asymp1/\log y
                    \qquad(y\ge3).
\]
Indeed for \(\ell>3\) we have
\(g(\ell)=(1+(\ell-1)\nu_\ell)/\ell^2\) with
\(\nu_\ell\) the number of degree-one primes over
\(\ell\) in \(K\). Apply Mertens' theorem for prime
ideals, since higher residue degrees and second powers
have convergent reciprocal sums. Equivalently the estimate
follows by partial summation from the prime ideal theorem
for this fixed field with its classical error term.

Use squarefree \(d\le D=Z^{1/40}\) supported on
\(L<\ell\le D^\delta\), \(\ell\nmid r\), with
\(0<\delta<1\) a sufficiently small absolute constant.
Extend \(g\) multiplicatively to squarefree integers.
For \(k\) a least common multiple of two such \(d\),
the count in the additional class with \(k\mid F(a,b)\)
is
\[
       (H^2/J)g(k)+O(Hk+Jk^2).
\]
There are \(J k^2g(k)\) residue pairs modulo \(Jk\)
by the Chinese remainder theorem. Count each coordinate
up to an error of one to get this formula.

For completeness put \(h(\ell)=g(\ell)/(1-g(\ell))\),
extend multiplicatively, and let
\(G=\sum_{d}h(d)\) over the indicated indices.
Choose real weights by the triangular equations
\[
          \sum_{d:\,j\mid d}\lambda_d g(d)
                           =\mu(j)h(j)/G .
\]
Inversion gives \(\lambda_1=1\) and
\(|\lambda_d|\le1/g(d)\le d^2\). The quadratic form
\(\sum_{d,e}\lambda_d\lambda_e g([d,e])\)
equals \(1/G\), by inserting
\(1/g((d,e))=\sum_{j\mid(d,e)}1/h(j)\).
Majorise the prime indicator by
\((\sum_{d\mid F(a,b)}\lambda_d)^2\), valid since
the prime values exceed \(D\). The count is at most
\[
        \frac{H^2}{JG}+O(H D^8+J D^{10}).
\]
In the full Euler product for \(G\), before truncation
at \(D\), the weighted mean of \(\log d\) is
\(\sum_\ell g(\ell)\log\ell\ll\delta\log D\).
Thus at least half the mass survives for small fixed
\(\delta\). By the product estimate and
\(\prod_{\ell\mid r}(1-g(\ell))^{-1}\le r\)
we obtain \(G\gg\log Z/(r\log L)\).
Summing over the small \(m'\) gives at most
\[
       O\left(\frac{H^2}{\log Z}\,
             (\log L)m^7\sum_{m'>L}m'^{-7}\right)
                              +o_M(H^2/\log Z).
\]
The implied constant in the first term is absolute.
First choose \(L\) large for the fixed \(m\), then take
\(Z\) large for the resulting progression. The excluded
pairs cannot account for all the distinct primes.
Testing complete finite lists proves effectiveness, without
requiring effective error terms in the prime asymptotic.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:prime91}]
Start with empty support and dovetail the enumeration of
\(W\) with a countable list of Frobenius requirements.
For each previously unseen pair \((t,j)\) use
Lemma~\ref{lem:oneprime91} once. For auxiliary steps
visit every finite Galois extension of \(\Q\) and every
conjugacy class infinitely often, as in
Theorem~\ref{th:uniform89}. Test compatibility with
\(47\bmod60\) by restriction in the compositum with
\(\Q(\zeta_{60})\). In each compatible case Chebotarev
supplies \(\gg Z/\log Z\) candidate primes between
\(Z\) and \(2Z\). Lemma~\ref{lem:plane91}(i) permits us
to add one without changing the list. Require each new
prime to exceed all earlier primes, \(2^{i^2}\), and
a point where \(b_0\) reaches \(i\), for the \(i\)-th
addition. This gives the stated recursion and sparsity.
The auxiliary steps give exactly the uniform decisions
of Theorem~\ref{th:uniform89} by its Frobenius argument,
with the single permitted class of \(\Q(\zeta_{60})\)
in place of its initial finite condition.

Every solution over \(R\) is already defined over some
finite stage. No old pair can acquire a new parameter
because its congruence condition is independent of
the support. Thus the resulting list gives precisely (i).
The unit calculation preceding Lemma~\ref{lem:finite91}
gives \eqref{eq:orbit91}. The equality \(p u^3=p'\)
for primes implies \(p=p'\) by valuations and then
\(u=1\). At a predecessor \(v\) the two coordinates are
\[
                X=(a+1)/3,\qquad
                Y=\big((b+f(v)a)/f(v)^8-1\big)/3 .
\]
These are positive integers since they are so at the
chosen parameter \(t\) and \(0<f(v)\le f(t)\).
Finally the surface is the graph of \(1/F\) over the
complement of three geometric lines in the plane. This
proves the geometric assertions.
\end{proof}

\subsection{An input domain of density close to one}

\begin{corollary}\label{cor:large91}
For every rational \(\epsilon>0\) one can compute an
increasing sequence of nonnegative integers \(t_i\)
forming a recursive set of computable natural density
greater than \(1-\epsilon\). On these parameters one
support as in Theorem~\ref{th:prime91} gives the
distinct output counts of a universal enumeration on
input \(i\), using just the points in
\(\Z_{>0}^2\times\mathcal P_S\).
In particular solubility of \eqref{eq:surface91} in
\(R^3\) is computably enumerable complete even on this
input domain. The same holds over any intermediate
domain between the two displayed witness domains.
\end{corollary}

\begin{proof}
For \(N\ge2\), retain the \(t\ge N\) having no strict
predecessor \(v\ge N\). This is an antichain and is
decidable by testing \(N\le v<t\). For fixed \(v\) the
congruence \eqref{eq:order91} is
\[
 \frac{f(v)^8}{9}\ \bigm|\ (t-v)(1+3(t+v)).
\]
The second factor is a unit at three. At every other
prime dividing \(f(v)\) the two linear factors have
distinct roots, since \(4f(v)=3+9(1+6v)^2\).
There are at most \(2^{\omega(f(v)/3)}\le f(v)\) classes
modulo \(f(v)^8/9\), where \(\omega\) counts distinct
prime factors. If \(v<t\le Z\) then
\(3f(v)^8\le f(Z)\), hence \(v\ll Z^{1/8}\).
The number excluded by strict predecessors at least \(N\)
is therefore bounded by
\[
     9Z\sum_{v\ge N} f(v)^{-7}
       +\sum_{v\ll Z^{1/8}}f(v)
        \le 9Z\sum_{v\ge N}v^{-14}+O(Z^{3/8}).
\]
Finite unions of the residue conditions have computable
density, unchanged by deleting their finite initial
segments. The displayed tail bound proves existence
and computability of the density and allows the required
choice of \(N\).

Enumerate the antichain in increasing order. Include
\((t_i,j)\) in \(W\) exactly when the universal
enumeration at input \(i\) prints \(j\).
No other parameter in this list can contribute a direction
at \(t_i\). The order formula and \eqref{eq:orbit91} now
give the count. Using program codes that print a single
symbol upon halting gives the completeness assertion.
\end{proof}

The change \(i\mapsto t_i\) is computable and of linear
growth. It need not be polynomial. For example \(0\preceq
3^8\), so every direction obtained at \(3^8\) also occurs
at zero. More generally no nonconstant integer polynomial
with nonnegative values on \(\mathbb N\) can have range
in an antichain. Fix one value \(v\), and add large
multiples of \(3f(v)^8\) to its argument. The new value
is strictly larger and has \(v\) as a predecessor.

\section[Polynomial inputs and four witnesses]{Polynomial inputs and four witnesses with one prime denominator}
\label{sec:four91}

In Corollary~\ref{cor:large91} the input transformation
is computable. We now give a fixed integer polynomial.
The fourth witness selects an integer from a family
depending on the input. To exclude extraneous solutions
over a localisation we must also test rational parameters.
A fourth power in the denominator makes the count of
these parameters small enough.

Write
\begin{equation}\label{eq:pad91}
 \begin{aligned}
 x&=4e+1,\qquad y=4w+1,\\
 T(e,w)&=1+(x^2+y^2)^2+x^2,\\
 Q(e,w,X,Y,V)&=P(T(e,w),X,Y,V),
 \end{aligned}
\end{equation}
with \(P\) as in \eqref{eq:surface91}.
Here \(T\) denotes a polynomial, and we use \(D\)
for a finite support of primes.

\begin{theorem}\label{th:four91}
Let \(W\subseteq\Z\times\mathbb N\) be computably
enumerable. For any sparsity bound \(b_0\) as in
Theorem~\ref{th:prime91} there is an infinite recursive
set \(S\) with the same bounds, residue class and
quadratic decision property. Put \(R=\Z[S^{-1}]\).
For every \(e\in R\) the following hold.
\begin{enumerate}
\item If \(e\notin\Z\), the equation \(Q=0\) has no
solution over \(R\). If \(e\in\Z\), its solutions with
\(V\in\mathcal P_S\) correspond bijectively to the
distinct \(j\) with \((e,j)\in W\).
All have \(w,X,Y\in\Z_{>0}\) and use distinct primes.
\item Every solution in \(R^4\) has the same \(w\) as
one of these points. Keeping \(w\) fixed, the entire
set of solutions above it is the orbit \eqref{eq:orbit91}
in the coordinates \(A,B,V\).
\item For every rational \(e\), the hypersurface is
smooth, geometrically integral and rational, of degree
\(196\) in the four witnesses. For fixed \(w\)
it is the quartic surface of \eqref{eq:surface91}.
\end{enumerate}
One choice of \(S\) suffices for all programs on ordinary
integer tuples, using integer polynomial transformations
of their inputs and rejecting nonintegral inputs in \(R\).
\end{theorem}

Thus one can take a single fixed polynomial in one input
and four witnesses for a computably enumerable complete
set. Solubility has the same truth value in
\(\Z_{>0}^3\times\mathcal P_S\) and in \(R^4\).
For the halting predicate one can arrange a unique point
in the former domain at each affirmative input. In the
latter domain the count is a count of orbits. No point
of these orbits has all four coordinates in \(\Z\).

\subsection{Possible rational parameters}

Let \(\mathcal V\) consist of all rational numbers \(v=n/d\ge1\)
in lowest terms for which \(d\) is a fourth power supported
on primes \(47\bmod60\), including \(d=1\). Put
\[
 m_v=d^2 f(v)=3d^2+27nd+81n^2,\qquad
 s_v=m_v/3.
\]
Then \((m_v,d)=1\), \(s_v\equiv1\bmod3\), and every
prime divisor of \(s_v\) is \(1\bmod3\), by the same
cyclotomic identity as before. In particular \(m_v\)
has no prime factor in the support and is odd.
For real \(U\ge1\) we have
\begin{equation}\label{eq:weight91}
 \#\{v\in\mathcal V:s_v\le U\}\ll U^{5/8}.
\end{equation}
Indeed \(27n^2\le s_v\) and \(d\le n\) is a fourth power.

The polynomial \(T\) is injective on \(\Z^2\).
The integer part of \(\sqrt{T-1}\) is \(x^2+y^2\),
since \(0\le x^2\le x^2+y^2\).
This recovers both squares, and the residues modulo four
recover both signs. For \(p\equiv47\bmod60\), if
\(a=\min(\nu_p(e),\nu_p(w))<0\), then
\[
     \nu_p(x^2+y^2)=2a,\qquad \nu_p(T(e,w))=4a,
\]
since \(-1\) is a nonsquare and the last two summands
\(1,x^2\) have higher valuations. Consequently
\(T(R^2)\subseteq\mathcal V\), and an integral value forces
both arguments to be integers.

For an integer \(t\ge1\), call \(v\in\mathcal V\) a
predecessor if
\begin{equation}\label{eq:pred91}
              3m_v^8\mid d^2f(t)-m_v .
\end{equation}
In particular \(m_v\mid f(t)\), so this property, including
the existence of a strict predecessor \(v\ne t\), is
decidable by a finite search. We call \(t\) isolated if
it has no strict predecessor in \(\mathcal V\).

\begin{lemma}\label{lem:padding91}
For every \(e\in\Z\) the set of \(w\in\Z_{>0}\)
such that \(T(e,w)\) is isolated has computable natural
density at least \(1-40/567\).
\end{lemma}
\begin{proof}
Take \(1\le w\le Z\) and write \(t=T(e,w)\).
If \eqref{eq:pred91} holds with \(v\ne t\), then \(v<t\). Indeed
if \(v>t\), the difference \(d^2f(t)-m_v\) lies
strictly between \(-m_v\) and zero. Thus
\[
  0<3m_v^8\le d^2 f(t)-m_v,\qquad
              s_v\ll_e Z^{8/7},
\]
using \(d^2\le m_v/3\) and \(f(T(e,w))=O_e(Z^8)\).

For each fixed \(v\) it suffices to bound the number of
solutions to \(d^2 f(T(e,w))-m_v\equiv0\bmod s_v^8\).
This polynomial in \(w\) has degree eight and its leading
coefficient \(81d^2 4^8\) is prime to \(s_v\).
For \(p^j\Vert s_v\), factor the polynomial over
\(\overline{\Q}_p\), with the valuation normalised at \(p\).
A solution must have distance at most \(p^{-j}\) from
one of the eight roots, by the valuation of the product.
Integers in any one of those balls occupy at most one
class modulo \(p^j\).
We can sharpen this by first factoring
\[
           f(t)-f(v)=27(t-v)(1+3(t+v)).
\]
The two roots in \(t\) are distinct modulo \(p\), since
\(4f(v)=3+9(1+6v)^2\) and \(p\mid s_v\).
One factor must therefore absorb the entire \(8j\).
Each factor as a polynomial in \(w\) has degree four
and unit leading coefficient. The same ball argument
gives at most eight classes modulo \(p^{2j}\) in all.
By the Chinese remainder theorem the count for \(v\)
is at most
\[
                   8^{\omega(s_v)}(Z/s_v^2+1).
\]
All primes dividing \(s_v\) are at least seven, so
\(8^{\omega(s_v)}\le(8/7)s_v\), separating the prime
seven. The sum of the main terms divided by \(Z\)
is at most
\[
  \frac87\sum_{v\in\mathcal V}\frac1{s_v}
       \le\frac8{189}
       \left(\sum_{n\ge1}n^{-2}
                   +\sum_{n\ge47^4}n^{-7/4}\right)
       <\frac{40}{567}.
\]
Indeed the first sum counts \(d=1\), and all other
denominators are at least \(47^4\), with at most
\(n^{1/4}\) possibilities. Use \(\pi^2/6\) and the
integral bound for the tail. For the endpoint errors
use \(8^{\omega(s)}\ll_\delta s^\delta\) for every
\(\delta>0\), by separating the finitely many primes
less than \(8^{1/\delta}\). Their total contribution is
\(O_{e,\delta}(Z^{5/7+8\delta/7})=o_e(Z)\)
for \(0<\delta<1/4\), by \eqref{eq:weight91}.
For a fixed finite list of \(v\), the exclusion is periodic
in \(w\) except for deleting the finitely many equalities
\(T(e,w)=v\). Truncating at \(n\le B\) gives a computable
density. The upper density of the omitted exclusions is at
most \((8/189)\sum_{n>B}n^{-7/4}\), by the same estimates.
This proves existence and computability of the density.
\end{proof}

\subsection{A finite test independent of future inversions}

For a finite support \(D\), keep a list of pairs
\((v,[a:b])\), with \(v\in\mathcal V\), primitive
\(a,b\in\Z\), \(a\equiv-1\bmod3\), and
\(F(a,b)\in\Z[D^{-1}]^\times\). Require
\begin{equation}\label{eq:latent91}
                 d^2 b + m_v a\equiv m_v^8\bmod 3m_v^8.
\end{equation}
We include the pair even before the primes dividing \(d\)
are inverted. Once they are inverted, the condition is
necessary and sufficient for this direction to occur at
\(v\). In fact
\[
       \frac{b+f(v)a}{f(v)^8}
          =\frac{d^{14}(d^2 b +m_v a)}{m_v^8},
        \qquad d^{14}\equiv1\bmod3 .
\]
The numerator \(d^2 b+m_v a\) in the test cannot be zero.
Since \(d^2\le m_v/3\), we obtain
\[
              m_v^7\le(4/3)\max(|a|,|b|).
\]
The list is finite and computable by Lemma~\ref{lem:finite91}
and \eqref{eq:weight91}. It is empty at the start by
the same unit proof, since \(3\mid b\) is still necessary.
All other estimates in Lemma~\ref{lem:plane91} concern
directions only and are unchanged.

\begin{lemma}\label{lem:isolated91}
For any isolated integer \(t\ge1\) there are arbitrarily
large permitted primes whose inversion adds exactly one
entry to this list, at \(t\). Its representative has
\(a,b>0\), \(F(a,b)=p\), and \(X,Y\in\Z_{>0}\).
Such a prime can be found effectively.
\end{lemma}
\begin{proof}
Use the progression and box of Lemma~\ref{lem:oneprime91}
with \(m=f(t)\). For any extra parameter \(v\) write
\(m'=m_v\). At each prime of \(m'\) the coordinate \(a\)
is a unit by primitivity and \eqref{eq:latent91}, and
the orders of \(b\) and \(m'\) are equal there.
At common primes the orders in \(m'\) and \(m\) therefore
agree. If \(m'\mid m\), then
\(d^2 m^8\equiv m'^8\bmod 3m'^8\). Subtract
\(d^2(b+ma)\equiv d^2m^8\bmod 3m'^8\)
from \eqref{eq:latent91}. As \(a\) is a unit at these
primes, the result is equivalent to \eqref{eq:pred91},
which forces \(v=t\).

Otherwise \(r=m'/\gcd(m',m)>1\) has all its prime
factors above \(L\), as before. The new residue condition
\(d^2 b+m'a\equiv0\bmod r^8\) still determines a
single second coordinate modulo \(r^8\) for each first
coordinate. We have \(m'\ll_M Z^{1/7}\), with \(Z\)
now the box parameter, and at most \(m'\) pairs \((n,d)\)
for each \(m'\), even ignoring the fourth power condition.
Thus the bound above \((\log Z)^2\) is now
\[
 \ll m^8 H^2\sum_{j>(\log Z)^2}j^{-7}
              +O_M(H Z^{2/7})=o_M(H^2/\log Z).
\]
Below that threshold the proof of the upper sieve is
unchanged, with \(J=r^8\). Its errors remain negligible
even after multiplication by a fixed power of \(\log Z\).
Its main term summed over the new list is at most
\[
      O\left(\frac{H^2}{\log Z}
                    (\log L)m^7\sum_{j>L}j^{-6}\right).
\]
We can still choose \(L\) before \(Z\) to keep a positive
proportion of the prime values. Testing the complete list
gives the asserted search.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:four91}]
Define \(w_{e,j}\) to be the \((j+1)\)-st positive
integer \(w\) with \(T(e,w)\) isolated. This is a total
computable function of \(e,j\), by Lemma~\ref{lem:padding91},
independent of membership in \(W\). When a new pair
\((e,j)\) appears, use Lemma~\ref{lem:isolated91}
at \(T(e,w_{e,j})\). Perform the auxiliary steps and impose
the growth conditions of Theorem~\ref{th:prime91}, now
testing the list \eqref{eq:latent91} at all stages.
Hence the union of the lists consists only of the
designated entries. If a solution occurs over \(R\),
its parameter is in \(\mathcal V\) and its entry belongs
to this union. In particular \(T(e,w)\) is integral.
The valuation calculation first makes \(e,w\) integral
and then injectivity recovers the intended pair.
Conversely each designated entry gives its required
solution. The unit calculation of \eqref{eq:orbit91}
supplies all others in that direction.

For a common support take a universal enumeration on
integer codes of a program, its arity and its integer
arguments, using repeated application of \(T\) with
a fixed outer tag encoding the program and arity.
At a fixed arity the bracketing is fixed. Decode the outer
pair first and reject malformed codes. Integer values of
the resulting polynomial on \(R\) force integrality at
each node of the coding, ending at the original arguments.
This proves the last assertion.

For fixed \(e\), the hypersurface is the graph of \(1/F\)
over the open subset \(F\ne0\) of affine three-space
with coordinates \(w,X,Y\). Here \(f(T)\) has degree
eight in \(w\), \(B\) has total degree \(65\), and
\(V F-1\) has degree \(196\). The asserted geometry
follows. Finally, if \(X,Y\) were integers at a solution
then \(w\) is already integral, so \(u a,u b\in\Z\)
would force \(u\in\Z\). The value \(1/(p u^3)\) cannot
be integral.
\end{proof}

For a small arithmetic example before padding, at \(t=0\)
take \((X,Y)=(8,6)\). Then
\[
         (A,B)=(23,124590),\qquad
             A^3+2B^3=3867938437170167 .
\]
This is a prime congruent to \(47\bmod60\), as can be
checked by trial division. The example checks the
coordinates only. It does not assert that this particular
prime passes the global list test.

\section[Integer polynomial values in a recursive prime set]{Sharp bounds for integer polynomial values in a recursive prime set}
\label{sec:target91}

We can remove the reciprocal variable from the question
if we retain the membership test for the same prime set.
For a fixed recursive set \(S\) of positive primes and
\(g\in\Z[x_1,\ldots,x_n]\), ask whether
\begin{equation}\label{eq:targetprime91}
               g(\Z^n)\cap S\ne\varnothing .
\end{equation}
Every variable here is an unrestricted integer. The
predicate on the value of \(g\) is an additional operation.
For instance, for \(g(X,Y)=47+60(X^2+Y^2)\) we are
asking whether \(S\) contains a prime of this particular
shape. We will require infinitely many such primes
for every admissible binary quadratic simultaneously.

\begin{theorem}\label{th:targetprime91}
In either Theorem~\ref{th:prime91} or
Theorem~\ref{th:four91}, the set \(S\) can be chosen
so that \eqref{eq:targetprime91} is decidable for
\emph{all} univariate polynomials and for all polynomials
of total degree at most two in any number of variables.
In either construction we can at the same time make
\eqref{eq:targetprime91} computably enumerable complete
for binary cubics. These cubics may all have homogeneous
part a product of three distinct linear forms over
\(\overline{\Q}\), irreducible over \(\Q\).
On each affirmative instance in the reduction the set
of integer pairs giving a value in \(S\) is a singleton
in the strictly positive quadrant.

In the second construction, for the same decision bounds,
one fixed polynomial in three integer witnesses suffices
for all computably enumerable predicates after polynomial
transformation of the input. It has degree \(195\) in
the witnesses, and gives exact counts of distinct outputs.
\end{theorem}

\subsection{Adding two requirements to the prime selection}

List all univariate integer polynomials of degree at least
two as \(h_1,h_2,\ldots\). At the \(i\)-th prime addition
exclude the values of \(h_1,\ldots,h_i\) on \(\Z\).
For each candidate prime this is a finite test by the
integer root bound. The number excluded up to \(X\)
is \(O_i(1+\sqrt X)\), since a polynomial of degree
\(r\) grows at least as a constant times \(|x|^r\)
outside a bounded interval. For an auxiliary prime in
Lemma~\ref{lem:plane91}(i) this loss is negligible.
In the boxes of Lemmas~\ref{lem:oneprime91}
and~\ref{lem:isolated91} the primes are \(O_M(Z^3)\),
so the loss is \(O_{i,M}(Z^{3/2})=o_M(H^2/\log Z)\)
at each fixed step. Here it matters that Heath-Brown
and Moroz count distinct primes.

Call an integer polynomial \(g(X,Y)\) eligible if it has
degree two, is primitive and irreducible over \(\Q\), has linearly independent
partial derivatives over \(\Q\), is unbounded above
on \(\Z^2\), and takes only values congruent to
\(47\bmod60\). Primitivity means that the coefficients
have greatest common divisor one. All these tests are
effective. For the upper bound test, diagonalise the
quadratic part over \(\Q\). A positive direction or
a nonzero linear term on its radical gives unboundedness
on integral multiples of a rational vector after clearing
denominators. In the remaining case completing squares
gives a rational upper bound.

By Iwaniec~\cite[Theorem~1]{Iwa91}, every eligible
polynomial represents
\(\gg_g X/(\log X)^{3/2}\) distinct positive primes
up to \(X\). Indeed its values are odd, and either of
his two estimates gives this lower bound.
Schedule each eligible polynomial infinitely often.
When its turn comes, add an auxiliary prime represented by
it, preserving the entire list of directions and satisfying
all current exclusions. Summing Lemma~\ref{lem:plane91}(i)
over dyadic intervals rules out at most \(X^{2/3+o(1)}\)
primes up to \(X\), with the old support fixed. The unary
exclusions still cost \(O_i(1+\sqrt X)\).
Thus arbitrarily large choices remain. Enumerate integer
pairs and test their values for primality and the finite
list conditions. This search terminates. Interleave these
steps with the previous ones, retaining every growth and
Frobenius requirement.

\subsection{The algorithms in one variable and in degree two}

For \(h_j\) it suffices to construct the first \(j-1\)
primes of \(S\) and test each for representation.
Constants use the recursive membership test. For a
nonconstant affine linear polynomial in any number of
variables the image is \(a+b\Z\) with computable \(b>0\).
Decide if this progression meets \(S\) by checking the
prime divisors of \(60b\) directly, then testing whether
the two residues \(a\bmod b\) and \(47\bmod60\) admit
a common unit class modulo \(\operatorname{lcm}(b,60)\).
Such a class meets \(S\) infinitely often by the auxiliary
Frobenius steps for cyclotomic fields.

Let \(g\) have degree two. Enumerate the classes of its
arguments modulo 60 where \(g\equiv47\). Substitute
\(\mathbf a+60\mathbf x\) separately for each class.
Continue to call the resulting polynomial \(g\).
If the content exceeds one, only a prime dividing it
could qualify. If \(g\) is bounded above, only finitely
many primes can qualify, with an effective bound as above.
In either case test this finite list using the algorithm
of Grunewald and Segal~\cite{GS68} for the integral
quadratic equations \(g=p\).

Suppose henceforth that \(g\) is primitive and unbounded
above. If it factors over \(\Q\), write it as a product
of two integral affine linear factors by Gauss's lemma.
One must take a value \(1\) or \(-1\). For each choice
solve the corresponding linear equation over the integers
and parametrise its solutions by an integral affine
lattice. This reduces the other factor, with the required
sign, to the affine case.

Suppose \(g\) is irreducible and write \(g=G+L+c\) in
homogeneous parts. No prime divides every value of \(g\).
This is immediate at two and follows at an odd prime
from primitivity and degree less than the prime in each
variable. In particular we can choose a value prime to
any prescribed nonzero integer, by the Chinese remainder
theorem. If \(L\) is nonzero on the radical of \(G\),
choose an integral vector \(r\) in that radical with
\(b=L(r)\ne0\). Choose \(\mathbf a\) so that
\(\gcd(g(\mathbf a),b)=1\). The values at
\(\mathbf a+r\Z\) form a progression of units modulo
\(|b|\), all \(47\bmod60\), and therefore meet \(S\).
If \(L\) vanishes on the radical and \(G\) has rank
one, \(g\) is a univariate polynomial in a primitive
integral linear form. To see integrality of the coefficients
evaluate on the multiples of a vector where that form
is one. This is exactly the unary case.

In the remaining case choose two integral vectors
\(u,v\) spanning a nondegenerate plane for \(G\),
with \(G(u)>0\). They exist by rational diagonalisation,
since \(g\) is unbounded above and \(L\) vanishes on the
radical. We claim that some
\[
        g_{\mathbf a}(X,Y)=g(\mathbf a+Xu+Yv)
\]
is eligible. First prescribe \(\mathbf a\) in a congruence
class making \(g(\mathbf a)\) prime to \(G(u)\).
Then the slice is primitive. Independence of its partial
derivatives is automatic. In rank two the plane projects
isomorphically onto the quotient by the radical. As \(g\)
descends to that quotient, the slice is irreducible.

In higher rank complete the square on the quotient and
split off the chosen plane orthogonally. The critical
value of the slice as a function of \(\mathbf a\) has
a nonzero quadratic part on the orthogonal complement.
We can choose \(\mathbf a\) in the prescribed congruence
class with nonzero critical value, since the class is
Zariski dense. The homogenised ternary quadratic then has
rank three, so the slice is absolutely irreducible.
In both cases the slice takes arbitrarily large values
and all are \(47\bmod60\). Our additional requirements
guarantee a positive answer. This completes the algorithm.

\begin{proof}[Conclusion of the proof of Theorem~\ref{th:targetprime91}]
For the first construction take a universal program
reporting just once if it halts. On the recursive
antichain in Corollary~\ref{cor:large91}, set
\[
         g_t(X,Y)=F(3X-1,-f(t)(3X-1)+f(t)^8(1+3Y)).
\]
A value \(p\in S\) gives exactly a point with \(V=1/p\).
Conversely every such point has integral positive first
two coordinates by Theorem~\ref{th:prime91}. Its count
is zero or one as required. The leading form is obtained
from \(A^3+2B^3\) by an invertible rational linear change,
so it is irreducible over \(\Q\) with distinct factors
over \(\overline{\Q}\). Enumerating the integer pairs
and testing membership in \(S\) gives the upper bound
on computability. In the second construction replace
\(t\) by \(T(e,w)\) and apply Theorem~\ref{th:four91}
in exactly the same equivalence. The degree drops by
one when \(V\) is removed.

In fact this second support gives the binary cubic
conclusion as well. Take \(W\) universal as in the proof
of Theorem~\ref{th:four91}. The map
\((e,j)\mapsto t=T(e,w_{e,j})\) is computable even for
pairs which will never appear. The full list above this
positive integer \(t\) has exactly one direction if
\((e,j)\in W\) and none otherwise. This follows from
injectivity on integer pairs, the predetermined indices,
and isolation in \(\mathcal V\). The same polynomial
\(g_t\) therefore gives the binary reduction on this
very support. Equivalently, over \(R\) the ternary quartic
\(Vg_t(X,Y)=1\) and the four-witness equation
\eqref{eq:pad91} have computably enumerable complete
solubility on the same ring, with the respective input
conventions.
\end{proof}

The threshold in \eqref{eq:targetprime91} concerns a
single polynomial with the specified value predicate.
Writing \(g=p\) with a new integer unknown and deleting
the requirement \(p\in S\) would give a solvable equation
at every input.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}